\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\pos}[1]{\left(#1\right)_+}
\newcommand{\ContributorName}{Yuxuan Wu}
\newcommand{\ContributorContact}{\texttt{wyx4015@gmail.com}}
\title{A sharp radius threshold for real residue systems}
\author{\ContributorName\\\small \ContributorContact}
\date{January 4, 2027}
\begin{document}
\maketitle
\begin{abstract}
Hesseling and Ram\'{i}rez ask whether the measure of a finite real
residue system is minimized by taking all shifts to be zero for every
positive radius. We show that this universal inequality holds exactly
for radii at most \(1/2\). For each radius greater than \(1/2\) we
give a counterexample with three distinct positive integer moduli,
and prove that no counterexample with only two moduli exists.
The positive result also holds when the radii are unequal but each
is at most \(1/2\). The counterexample for every radius greater than
\(1/2\) is accompanied by a Lean formalization.
\end{abstract}

\section{Introduction}
Let \(n_1,\dots,n_\ell\) be positive integers, let
\(a_1,\dots,a_\ell\in\R\), let \(\varepsilon>0\), and put
\(L=\operatorname{lcm}(n_1,\ldots,n_\ell)\). Define
\[
R_\varepsilon(\boldsymbol a;\boldsymbol n)
 =\bigcup_{i=1}^{\ell}([a_i-\varepsilon,a_i+\varepsilon]+n_i\Z),
\qquad
F_\varepsilon(\boldsymbol a;\boldsymbol n)
 =\mu\bigl(R_\varepsilon(\boldsymbol a;\boldsymbol n)\cap[0,L]\bigr),
\]
where \(\mu\) is Lebesgue measure. Hesseling and Ram\'{i}rez
\cite[Theorem~1.2]{HR} proved that for dyadic radii
\(\varepsilon=2^{-j}\) with \(j\geq 1\),
\[
 F_\varepsilon(\boldsymbol a;\boldsymbol n)
 \geq F_\varepsilon(\boldsymbol 0;\boldsymbol n).
 \tag{1}\label{eq:rogers}
\]
Their Problem~1.6 asks whether \eqref{eq:rogers} holds for all
positive radii. This is the real-residue analogue of a classical
inequality of Rogers for unions of integer residue classes, as
recorded in \cite[p.~242]{HRoth}. We determine the exact range.

\begin{theorem}\label{thm:main}
For a fixed \(\varepsilon>0\), inequality \eqref{eq:rogers} holds
for every finite list of positive integer moduli and real shifts
if and only if \(\varepsilon\leq 1/2\).
For every \(\varepsilon>1/2\) there is a counterexample using three
distinct integer moduli. No counterexample at any radius is possible
with fewer than three moduli.
\end{theorem}

The sharp positive direction follows from a fractional-part slicing
argument using the discrete inequality. The negative direction is
the scaled family \((6m,10m,15m)\) with shifts \((0,0,5m)\).
We first prove the positive direction in a more general form.

\section{The small-radius inequality}
For possibly unequal radii \(\boldsymbol\varepsilon
=(\varepsilon_1,\dots,\varepsilon_\ell)\), write
\[
 F_{\boldsymbol\varepsilon}(\boldsymbol a;\boldsymbol n)
 =\mu\left([0,L]\cap\bigcup_i
 ([a_i-\varepsilon_i,a_i+\varepsilon_i]+n_i\Z)\right).
\]

\begin{lemma}[Discrete compression]\label{lem:discrete}
Let \(S\subseteq\{1,\dots,\ell\}\). For any integers \(b_i\)
with \(i\in S\), the union of the residue classes \(b_i+n_i\Z\)
in \(\Z/L\Z\) has cardinality at least that of the union of the
classes \(n_i\Z\) in \(\Z/L\Z\).
\end{lemma}
\begin{proof}
This is Rogers's discrete inequality; we include a proof. If \(L=1\)
the assertion is immediate. Otherwise write
\(L=\prod_p p^{e_p}\), and use the Chinese remainder theorem to
identify \(\Z/L\Z\), as a set, with the product of the base-\(p\)
digit spaces of lengths \(e_p\). A residue class modulo \(n_i\)
fixes precisely the lowest \(v_p(n_i)\) digits in each prime-power
component; all other digits are unconstrained.

Fix one digit position and all the other digits. Each residue class
has, on this fiber, an empty intersection, the whole fiber, or
one point. Change the specified value of that digit to zero in
every class that constrains it. Empty and whole-fiber intersections
are unchanged, and all singletons in this fiber coalesce.
Therefore the cardinality of the union cannot increase.
Repeat this compression over all the digit positions. The resulting
classes are exactly the zero classes stated in the lemma.
\end{proof}

\begin{theorem}[Unequal small radii]\label{thm:unequal}
For every \(0<\varepsilon_i\leq 1/2\), all positive integer
moduli \(n_i\), and real shifts \(a_i\), one has
\[
 F_{\boldsymbol\varepsilon}(\boldsymbol a;\boldsymbol n)
 \geq
 F_{\boldsymbol\varepsilon}(\boldsymbol 0;\boldsymbol n).
\]
In fact,
\[
 F_{\boldsymbol\varepsilon}(\boldsymbol 0;\boldsymbol n)
 =\sum_{t=0}^{L-1}\max_{i:n_i\mid t}2\varepsilon_i,
 \tag{2}\label{eq:zero}
\]
where the maximum over the empty set is zero.
\end{theorem}
\begin{proof}
Write each point of \([0,L)\) uniquely as \(t+u\), where
\(t\in\{0,\ldots,L-1\}\) and \(u\in[0,1)\). Apart from
finitely many endpoint values of \(u\), the interval
\[
 [a_i-\varepsilon_i-u,a_i+\varepsilon_i-u]
\]
contains either no integer or exactly one integer \(b_i(u)\).
This follows from its length \(2\varepsilon_i\leq 1\).
For these \(u\), membership of \(t+u\) in the \(i\)-th family
is therefore equivalent to \(t\equiv b_i(u)\pmod{n_i}\) when
that integer exists.

Let \(E_i\subseteq[0,1)\) consist of those \(u\) for which
the interval contains an integer. On the unit circle \(E_i\)
is an arc of length \(2\varepsilon_i\), centered at
\(a_i\bmod 1\); we disregard endpoints, which have measure zero.
Apply Lemma~\ref{lem:discrete} on each slice with
\(S=\{i:u\in E_i\}\), and integrate in \(u\). Interchanging
the finite sum with the integral gives
\[
\begin{aligned}
 F_{\boldsymbol\varepsilon}(\boldsymbol a;\boldsymbol n)
 &\geq \int_0^1\sum_{t=0}^{L-1}
      \mathbf{1}_{\bigcup_{i:n_i\mid t}E_i}(u)\,du \\
 &=\sum_{t=0}^{L-1}\mu\left(\bigcup_{i:n_i\mid t}E_i\right)\\
 &\geq\sum_{t=0}^{L-1}\max_{i:n_i\mid t}2\varepsilon_i.
\end{aligned}
\]
When all shifts vanish, the arcs \(E_i\) have the same center
and are nested. Moreover, for \(0<u<1/2\) all active residue
classes are zero, and for \(1/2<u<1\) all active classes are
minus one. In the latter case a common translation in
\(\Z/L\Z\) preserves the cardinality of the union.
Consequently both inequalities are equalities for the zero shifts,
proving \eqref{eq:zero} and the result.
\end{proof}

\section{A counterexample for every larger radius}
Suppose \(\varepsilon>1/2\), and take \(m=\lceil\varepsilon\rceil\).
Then \(m\) is a positive integer satisfying
\[
 m<2\varepsilon\leq 2m.
\]
Indeed, if \(\varepsilon\leq1\) then \(m=1\), and otherwise
\(m<\varepsilon+1<2\varepsilon\).
Set
\[
 \boldsymbol n=(6m,10m,15m),\qquad
 \boldsymbol a=(0,0,5m),\qquad L=30m.
\]
The distinct centers in one period, divided by \(m\), and their
cyclic gaps are as follows:
\[
\begin{array}{c|l|l}
 & \text{centers} & \text{successive cyclic gaps}\\\hline
 \boldsymbol 0&0,6,10,12,15,18,20,24&6,4,2,3,3,2,4,6\\
 \boldsymbol a&0,5,6,10,12,18,20,24&5,1,4,2,6,2,4,6
\end{array}
\]
Between consecutive centers on a circle, separated by a gap of
length \(g\), the covered portion has length \(\min(g,2\varepsilon)\).
Indeed every point in that gap is closest to one of its endpoints.
Thus the total covered length is the sum of these minima over
all cyclic gaps. Since all zero-shift gaps are at least \(2m\),
whereas the shifted list has exactly one gap of length \(m\)
and the remaining gaps at least \(2m\), we obtain
\[
 F_\varepsilon(\boldsymbol 0;\boldsymbol n)=16\varepsilon,
 \qquad
 F_\varepsilon(\boldsymbol a;\boldsymbol n)=14\varepsilon+m.
\]
In particular
\[
 F_\varepsilon(\boldsymbol 0;\boldsymbol n)-
 F_\varepsilon(\boldsymbol a;\boldsymbol n)=2\varepsilon-m>0.
\]
For instance, with \(\varepsilon=1\) the respective measures are
\(16\) and \(15\) in the period of length \(30\).
This proves the sharp negative direction.

\section{Two moduli never suffice}
For one modulus the measure within a period is independent of the
shift. Suppose there are two moduli \(n_1,n_2\), and put
\(w=2\varepsilon\), \(g=\gcd(n_1,n_2)\), and
\(L=\operatorname{lcm}(n_1,n_2)\).
If \(w\geq\min(n_1,n_2)\), one family already covers the line
and the result is immediate. We can therefore suppose that
\(w<\min(n_1,n_2)\); in this case the intervals in each family
are disjoint apart from null boundary sets.

Let \(s=a_1-a_2\). Each family has fixed measure over a period,
so minimizing the union is equivalent to maximizing their intersection.
For two intervals of length \(w\) whose centers differ by \(d\),
the overlap is \(\pos{w-|d|}\). Summing over pairs of centers,
modulo simultaneous translation by \(L\), the intersection over
one period is therefore
\[
 I(s)=\sum_{j\in\Z}\pos{w-|s+jg|}.
\]
To justify the multiplicity in this formula, for a fixed integer
\(j\) the solutions of \(n_1u-n_2v=jg\) with \(u,v\in\Z\)
form a single orbit under the shift
\((u,v)\mapsto(u+n_2/g,v+n_1/g)\), corresponding exactly to
simultaneous translation by \(L\). Disjointness within either
family ensures that this counts the intersection without excess
multiplicity almost everywhere.

Define the \(g\)-periodic function
\[
 D(x)=\sum_{j\in\Z}\mathbf{1}_{[0,w]}(x+jg).
\]
Expanding the product and using the partition of \(\R\) into
length-\(g\) intervals yields
\[
 I(s)=\int_0^g D(x)D(x+s)\,dx.
\]
By Cauchy--Schwarz and periodicity,
\[
 I(s)\leq
 \left(\int_0^g D(x)^2\,dx\right)^{1/2}
 \left(\int_0^g D(x+s)^2\,dx\right)^{1/2}=I(0).
\]
Thus the total union is minimized at zero shifts. This completes
the proof of Theorem~\ref{thm:main}.

\section*{Formalization and methodology}
The accompanying file \texttt{anc/ResidueSystems.lean} formalizes
the strict counterexample for every real \(\varepsilon>1/2\)
in Lean 4.19.0 with mathlib v4.19.0, using the actual Lebesgue
measure of three families restricted to their common period.
The original verification record reports successful compilation
of \texttt{RealResidue.counterexamples} with only the standard
axioms \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. This formalization does not cover the
small-radius theorem, the exact difference formula, or the
minimality of three moduli, which are proved in the text.
The source was extracted unchanged; the supplied verification
record is not a new independent compilation.

OpenAI ChatGPT was used in problem selection, proof discovery,
mathematical checking, Lean formalization, and preparation of
the manuscript. The English version was prepared from the
initial research report with additional AI-assisted editing.
ChatGPT Pro was used for the research and formalization, and
ChatGPT Dot assisted with literature checks and manuscript editing.
The exact model-version identifiers have not been independently
verified. The contributor's extent of human understanding is
disclosed separately in the repository submission metadata.

\end{document}